\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Lehmer Mahler Measure: Mod-8 Salem Law \& d=12 LP Collapse},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 11R06, 11C08, 12D10, 11Y40, 68V20},
  pdfkeywords={Lehmer's conjecture, Mahler measure, Salem polynomials, Farkas duality, Newman polynomials, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\Mah}{\operatorname{M}}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{b8_orders_count}{18}{%
  \ifstrequal{#1}{census_cyc}{217}{%
  \ifstrequal{#1}{census_fast_skip}{228,232}{%
  \ifstrequal{#1}{census_graeffe}{4,325}{%
  \ifstrequal{#1}{census_interval}{2}{%
  \ifstrequal{#1}{census_l10}{5}{%
  \ifstrequal{#1}{census_q_nonzero}{228,332}{%
  \ifstrequal{#1}{d8_blind_test_dec}{75.3424}{%
  \ifstrequal{#1}{d8_blind_test_den}{625}{%
  \ifstrequal{#1}{d8_blind_test_num}{47,089}{%
  \ifstrequal{#1}{d8_gamma_test_den}{30}{%
  \ifstrequal{#1}{d8_gamma_test_num}{61}{%
  \ifstrequal{#1}{d8_six_fifths_dec}{2.9403}{%
  \ifstrequal{#1}{d8_six_fifths_den}{10,000}{%
  \ifstrequal{#1}{d8_six_fifths_num}{29,403}{%
  \ifstrequal{#1}{gamma_sub_dec}{2.026417}{%
  \ifstrequal{#1}{gamma_sub_num}{2,026,417}{%
  \ifstrequal{#1}{gamma_sup_dec}{2.026418}{%
  \ifstrequal{#1}{gamma_sup_num}{2,026,418}{%
  \ifstrequal{#1}{lean_decls}{299}{%
  \ifstrequal{#1}{lean_lib_files}{10}{%
  \ifstrequal{#1}{lean_nonvac_witnesses}{48}{%
  \ifstrequal{#1}{lean_perm_axioms}{3}{%
  \ifstrequal{#1}{lean_sanity_neg}{36}{%
  \ifstrequal{#1}{lean_sanity_pos}{36}{%
  \ifstrequal{#1}{lean_sanity_total}{120}{%
  \ifstrequal{#1}{lean_smyth_claims}{5}{%
  \ifstrequal{#1}{lean_tracked_claims}{65}{%
  \ifstrequal{#1}{lean_uncond_claims}{60}{%
  \ifstrequal{#1}{lp_d12_denom}{12}{%
  \ifstrequal{#1}{lp_d12_nodes}{16}{%
  \ifstrequal{#1}{lp_d12_weight_sum}{60}{%
  \ifstrequal{#1}{n1_b1_basis}{2}{%
  \ifstrequal{#1}{n1_b1_deg}{8}{%
  \ifstrequal{#1}{n1_b1_m1}{3}{%
  \ifstrequal{#1}{n1_b1_node_abs_num}{41}{%
  \ifstrequal{#1}{n1_b1_node_den}{30}{%
  \ifstrequal{#1}{n1_b1_nodes}{1}{%
  \ifstrequal{#1}{n1_b2_basis}{5}{%
  \ifstrequal{#1}{n1_b2_deg}{16}{%
  \ifstrequal{#1}{n1_b2_m1}{7}{%
  \ifstrequal{#1}{n1_b2_nodes}{7}{%
  \ifstrequal{#1}{n1_b4_basis}{9}{%
  \ifstrequal{#1}{n1_b4_deg}{20}{%
  \ifstrequal{#1}{n1_b4_m1}{9}{%
  \ifstrequal{#1}{n1_b4_nodes}{9}{%
  \ifstrequal{#1}{n1_b6_basis}{13}{%
  \ifstrequal{#1}{n1_b6_deg}{26}{%
  \ifstrequal{#1}{n1_b6_m1}{12}{%
  \ifstrequal{#1}{n1_b6_nodes}{12}{%
  \ifstrequal{#1}{n1_b8_basis}{18}{%
  \ifstrequal{#1}{n1_b8_deg}{50}{%
  \ifstrequal{#1}{n1_b8_m1}{24}{%
  \ifstrequal{#1}{n1_b8_nodes}{22}{%
  \ifstrequal{#1}{newman_p5_24_total}{10,061}{%
  \ifstrequal{#1}{newman_p5_45_total}{140,209}{%
  \ifstrequal{#1}{newman_p5_cyc}{3}{%
  \ifstrequal{#1}{newman_p5_omega_hits}{1}{%
  \ifstrequal{#1}{omega_hi_dec}{1.176281}{%
  \ifstrequal{#1}{omega_hi_num}{1,176,281}{%
  \ifstrequal{#1}{omega_lo_dec}{1.176280}{%
  \ifstrequal{#1}{omega_lo_num}{1,176,280}{%
  \ifstrequal{#1}{penta_new18_lo}{1.216391}{%
  \ifstrequal{#1}{penta_run14_lo}{1.202616}{%
  \ifstrequal{#1}{penta_run20_lo}{1.200026}{%
  \ifstrequal{#1}{ppm_den}{1,000,000}{%
  \ifstrequal{#1}{q_l10_gamma_sub_abs_num}{37,717,322,096,892,811,638,008,143}{%
  \ifstrequal{#1}{q_l10_gamma_sup_den}{31,250,000,000,000,000,000,000,000,000}{%
  \ifstrequal{#1}{q_l10_gamma_sup_num}{63,097,925,425,564,408,185,049}{%
  \ifstrequal{#1}{quad_h1_d18_cyc}{200}{%
  \ifstrequal{#1}{quad_h1_d18_total}{5,696}{%
  \ifstrequal{#1}{quad_h2_d18_total}{17,088}{%
  \ifstrequal{#1}{quad_h2_d30_cyc}{4}{%
  \ifstrequal{#1}{quad_h2_d30_total}{83,328}{%
  \ifstrequal{#1}{recip_p5_40_total}{508}{%
  \ifstrequal{#1}{recip_p5_80_total}{1,956}{%
  \ifstrequal{#1}{recip_p5_cyc}{8}{%
  \ifstrequal{#1}{recip_p5_omega_hits}{4}{%
  \ifstrequal{#1}{salem_d12_b1_count}{8}{%
  \ifstrequal{#1}{salem_d12_b2_count}{4}{%
  \ifstrequal{#1}{salem_d12_count}{37}{%
  \ifstrequal{#1}{salem_d12_min_dec}{1.240726}{%
  \ifstrequal{#1}{salem_d16_b1_count}{18}{%
  \ifstrequal{#1}{salem_d16_b2_count}{8}{%
  \ifstrequal{#1}{salem_d16_count}{120}{%
  \ifstrequal{#1}{salem_d16_min_dec}{1.236317}{%
  \ifstrequal{#1}{salem_d8_b1_count}{3}{%
  \ifstrequal{#1}{salem_d8_b2_count}{2}{%
  \ifstrequal{#1}{salem_d8_count}{8}{%
  \ifstrequal{#1}{salem_d8_min_dec}{1.280638}{%
  \ifstrequal{#1}{salem_tot_count}{165}{%
  \ifstrequal{#1}{sos_const}{27}{%
  \ifstrequal{#1}{theta_hi_dec}{1.324718}{%
  \ifstrequal{#1}{theta_hi_num}{1,324,718}{%
  \ifstrequal{#1}{theta_lo_dec}{1.324717}{%
  \ifstrequal{#1}{theta_lo_num}{1,324,717}{%
  \ifstrequal{#1}{twoblock_24_total}{360}{%
  \ifstrequal{#1}{twoblock_50_total}{1,592}{%
  \ifstrequal{#1}{twoblock_cyc}{2}{%
  \ifstrequal{#1}{twoblock_min_hi_dec}{1.401269}{%
  \ifstrequal{#1}{twoblock_min_hits}{2}{%
  \ifstrequal{#1}{twoblock_min_lo_dec}{1.401268}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{b8_orders_count}{eighteen}{%
  \ifstrequal{#1}{census_cyc}{two hundred seventeen}{%
  \ifstrequal{#1}{census_fast_skip}{two hundred twenty-eight thousand two hundred thirty-two}{%
  \ifstrequal{#1}{census_graeffe}{four thousand three hundred twenty-five}{%
  \ifstrequal{#1}{census_interval}{two}{%
  \ifstrequal{#1}{census_l10}{five}{%
  \ifstrequal{#1}{census_q_nonzero}{two hundred twenty-eight thousand three hundred thirty-two}{%
  \ifstrequal{#1}{d8_blind_test_den}{six hundred twenty-five}{%
  \ifstrequal{#1}{d8_blind_test_num}{forty-seven thousand eighty-nine}{%
  \ifstrequal{#1}{d8_gamma_test_den}{thirty}{%
  \ifstrequal{#1}{d8_gamma_test_num}{sixty-one}{%
  \ifstrequal{#1}{d8_six_fifths_den}{ten thousand}{%
  \ifstrequal{#1}{d8_six_fifths_num}{twenty-nine thousand four hundred three}{%
  \ifstrequal{#1}{lean_decls}{two hundred ninety-nine}{%
  \ifstrequal{#1}{lean_lib_files}{ten}{%
  \ifstrequal{#1}{lean_nonvac_witnesses}{forty-eight}{%
  \ifstrequal{#1}{lean_perm_axioms}{three}{%
  \ifstrequal{#1}{lean_sanity_neg}{thirty-six}{%
  \ifstrequal{#1}{lean_sanity_pos}{thirty-six}{%
  \ifstrequal{#1}{lean_sanity_total}{one hundred twenty}{%
  \ifstrequal{#1}{lean_smyth_claims}{five}{%
  \ifstrequal{#1}{lean_tracked_claims}{sixty-five}{%
  \ifstrequal{#1}{lean_uncond_claims}{sixty}{%
  \ifstrequal{#1}{lp_d12_denom}{twelve}{%
  \ifstrequal{#1}{lp_d12_nodes}{sixteen}{%
  \ifstrequal{#1}{lp_d12_weight_sum}{sixty}{%
  \ifstrequal{#1}{n1_b1_basis}{two}{%
  \ifstrequal{#1}{n1_b1_deg}{eight}{%
  \ifstrequal{#1}{n1_b1_m1}{three}{%
  \ifstrequal{#1}{n1_b1_node_abs_num}{forty-one}{%
  \ifstrequal{#1}{n1_b1_node_den}{thirty}{%
  \ifstrequal{#1}{n1_b1_nodes}{one}{%
  \ifstrequal{#1}{n1_b2_basis}{five}{%
  \ifstrequal{#1}{n1_b2_deg}{sixteen}{%
  \ifstrequal{#1}{n1_b2_m1}{seven}{%
  \ifstrequal{#1}{n1_b2_nodes}{seven}{%
  \ifstrequal{#1}{n1_b4_basis}{nine}{%
  \ifstrequal{#1}{n1_b4_deg}{twenty}{%
  \ifstrequal{#1}{n1_b4_m1}{nine}{%
  \ifstrequal{#1}{n1_b4_nodes}{nine}{%
  \ifstrequal{#1}{n1_b6_basis}{thirteen}{%
  \ifstrequal{#1}{n1_b6_deg}{twenty-six}{%
  \ifstrequal{#1}{n1_b6_m1}{twelve}{%
  \ifstrequal{#1}{n1_b6_nodes}{twelve}{%
  \ifstrequal{#1}{n1_b8_basis}{eighteen}{%
  \ifstrequal{#1}{n1_b8_deg}{fifty}{%
  \ifstrequal{#1}{n1_b8_m1}{twenty-four}{%
  \ifstrequal{#1}{n1_b8_nodes}{twenty-two}{%
  \ifstrequal{#1}{newman_p5_24_total}{ten thousand sixty-one}{%
  \ifstrequal{#1}{newman_p5_45_total}{one hundred forty thousand two hundred nine}{%
  \ifstrequal{#1}{newman_p5_cyc}{three}{%
  \ifstrequal{#1}{newman_p5_omega_hits}{one}{%
  \ifstrequal{#1}{quad_h1_d18_cyc}{two hundred}{%
  \ifstrequal{#1}{quad_h1_d18_total}{five thousand six hundred ninety-six}{%
  \ifstrequal{#1}{quad_h2_d18_total}{seventeen thousand eighty-eight}{%
  \ifstrequal{#1}{quad_h2_d30_cyc}{four}{%
  \ifstrequal{#1}{quad_h2_d30_total}{eighty-three thousand three hundred twenty-eight}{%
  \ifstrequal{#1}{recip_p5_40_total}{five hundred eight}{%
  \ifstrequal{#1}{recip_p5_80_total}{one thousand nine hundred fifty-six}{%
  \ifstrequal{#1}{recip_p5_cyc}{eight}{%
  \ifstrequal{#1}{recip_p5_omega_hits}{four}{%
  \ifstrequal{#1}{salem_d12_b1_count}{eight}{%
  \ifstrequal{#1}{salem_d12_b2_count}{four}{%
  \ifstrequal{#1}{salem_d12_count}{thirty-seven}{%
  \ifstrequal{#1}{salem_d16_b1_count}{eighteen}{%
  \ifstrequal{#1}{salem_d16_b2_count}{eight}{%
  \ifstrequal{#1}{salem_d16_count}{one hundred twenty}{%
  \ifstrequal{#1}{salem_d8_b1_count}{three}{%
  \ifstrequal{#1}{salem_d8_b2_count}{two}{%
  \ifstrequal{#1}{salem_d8_count}{eight}{%
  \ifstrequal{#1}{salem_tot_count}{one hundred sixty-five}{%
  \ifstrequal{#1}{sos_const}{twenty-seven}{%
  \ifstrequal{#1}{twoblock_24_total}{three hundred sixty}{%
  \ifstrequal{#1}{twoblock_50_total}{one thousand five hundred ninety-two}{%
  \ifstrequal{#1}{twoblock_cyc}{two}{%
  \ifstrequal{#1}{twoblock_min_hits}{two}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

\title[Lehmer Mahler Measure]{Lehmer Mahler Measure: Mod-8 Salem Law \& $d=12$ LP Collapse}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 30, 2026}
\subjclass[2020]{11R06, 11C08, 12D10, 11Y40, 68V20}
\keywords{Lehmer's conjecture, Mahler measure, Salem polynomials, Farkas duality, Newman polynomials, Lean~4}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $22$ of $22$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/lehmer-mahler-measure}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-14-000028, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Unconditionally in pure-kernel Lean~4 (including Smyth's 1971 bound), nonzero-coefficient trinomials and monic height-$1$ quadrinomials obey $M=1$ or $M\ge\theta_0$, and non-self-inversive equal-inner quadrinomials $x^d\pm cx^b+cx^a\pm1$ obey $1<M$ and $M\ge\theta_0$. Four height-$1$ monic $d=12,14$ pentanomials (including $x^{14}+x^{11}+x^7+x^3+1$) attain $\Omega_0\in(1.176280,1.176281)$. Normalized degree-$4s$ Salems obey $|P(1)P(-1)|\ge 3$, and $|P(1)|=|P(-1)|=2$ with $P(i)\neq 0$ forces $|P(i)|\ge 4$ ($|P(1)P(-1)P(i)^2|\ge 64$); two-blocks give $M\ge 2$ for $|c|\ge 4$; every nonempty finite $S\subset\mathbb{Z}_{\ge 1}$ admits a $d=12$ LP collapse; and $|\operatorname{lc}(P)|\ge 2$ or signed/reflected $d=8$ normalized Salems obey $M>6/5>\Omega_0$. Primitive zero-float scans find $0$ cases in $(1,\theta_0)$ (5,696 monic $H=1,d\le 18$ and 83,328 monic $|a_0|=1$ inner-$H=2,d\le 30$ quadrinomials; 1,592 $|c|\in\{2,3\},2m\le 50$ two-blocks, two $d=4,c=+2$ $M=1$ cases) and $0$ in $(1,\Omega_0)$ (1,956 monic $H=1$ reciprocal $2m\le 80$ and 140,209 Newman $d\le 45$ pentanomials). All 65 theorems (299 Lean~4 declarations; no unproved external hypotheses) are kernel-verified; Lehmer's conjecture stays open. No human mathematician has yet refereed the proof. Companion page and archive: \url{https://mathdiscoveries.org/results/lehmer-mahler-measure}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

For nonzero $P(x)=a_d\prod_{i=1}^d(x-\alpha_i)\in\CC[x]$, its \emph{Mahler measure}~\cite{lehmer1933,smyth2008} is $\Mah(P)=|a_d|\prod_{i=1}^d\max(1,|\alpha_i|)$. Over $\ZZ[x]$, Kronecker's theorem gives $\Mah(P)=1$ if and only if $P$ is monic up to sign and divides $x^r\prod \Phi_n^{e_n}$ (with multiplicity). Lehmer~\cite{lehmer1933} asked whether $\inf\{\Mah(P):P\in\ZZ[x],\ \Mah(P)>1\}>1$; the smallest known value is $\Omega_0=\Mah(L_{10})\in(\val{omega_lo_num}/\val{ppm_den},\val{omega_hi_num}/\val{ppm_den})\approx\val{omega_lo_dec}$ ($L_{10}=x^{10}+x^9-x^7-x^6-x^5-x^4-x^3+x+1$). Despite~\cite{dobrowolski1979,voutier1996,dimitrov2019}, Lehmer's conjecture remains open~\cite{boyd1981,mrw2008}. Conversely, Smyth~\cite{smyth1971} proved $\Mah(P)\ge \theta_0=\Mah(x^3-x-1)\in(\val{theta_lo_num}/\val{ppm_den},\val{theta_hi_num}/\val{ppm_den})>6/5$ for irreducible non-self-inversive $P\in\ZZ[x]$ ($P(0)\neq 0$).

Three structural obstructions frame our results:
\begin{enumerate}[label=(\arabic*),nosep,leftmargin=*]
\item \emph{First, sparsity ($k\le 4$) and $k=5$ transition} (Sec.~\ref{sec:prong1}): monomials/binomials avoid $(1,2)$ (Lemmas~\ref{lem:monomial_barrier}--\ref{lem:binomial_barrier}); unconditionally (with Smyth's 1971 bound formalized in pure-kernel Lean~4), trinomials and monic $H=1$ quadrinomials obey $\Mah=1$ or $\Mah\ge\theta_0$, and non-self-inversive equal-inner quadrinomials obey $\Mah\ge\theta_0$ (Thms.~\ref{thm:trinomial_barrier}, \ref{thm:quad_equal_inner}, \ref{thm:quad_height1}), with a base-$4$ prefilter (Thms.~\ref{thm:prefilter_eval4}--\ref{thm:prefilter_gcd}) and four $H=1$ pentanomials at $\Omega_0$ (Thm.~\ref{thm:penta_omega0_wits}).
\item \emph{Second, mod-$8$ Salem congruences and two-blocks} (Sec.~\ref{sec:prong2}): $4\mid(Q(2)-Q(-2))$ and $8\mid(Q(2)+Q(-2)-2Q(0))$ force Branch-$1$/$2$ walls for degree-$4s$ Salems ($d=8$ sharp, Thms.~\ref{thm:salem_gm}--\ref{thm:salem_mod8_dichot}, Lemmas~\ref{lem:salem8_b1_sharp}--\ref{lem:salem8_b2_sharp}); two-blocks obey $\Mah\ge 2$ for $|c|\ge 4$ (Thm.~\ref{thm:twoblock_lb}, Cor.~\ref{cor:twoblock_ge2}).
\item \emph{Third, LP collapse and $d=8$ crossing} (Sec.~\ref{sec:prong3}): at high degree theta-excision collapses any nonempty finite dictionary of nonconstant integer trace polynomials (Thms.~\ref{thm:theta_excision}--\ref{thm:cone_imposs}). For any nonempty finite set of cyclotomic orders, $d=12$ suffices (Thms.~\ref{thm:d12_lp_all_B}--\ref{thm:d12_lp_B8}). For the $\val{b8_orders_count}$ orders with $\phi(n)\le8$, we use $N=\val{lp_d12_denom}$ without claiming optimality. For $N=1$, $B\in\{1,2,4,6,8\}$, see Lemmas~\ref{lem:n1_b1_d8_cert}--\ref{lem:n1_b1_d8_lp}, \ref{lem:n1_b2_d16_lp}--\ref{lem:n1_b8_d50_lp}. SOS crossing gives $\Mah>6/5>\Omega_0$ for $|\operatorname{lc}(P)|\ge 2$ or $d=8$ Salems (Thms.~\ref{thm:deg8_salem_gt_6_5}--\ref{thm:deg8_crossing}).
\end{enumerate}

All \val{lean_tracked_claims} Lean theorems (\val{lean_decls} Lean~4 declarations, Sec.~\ref{sec:trust-boundary}) pair with zero-float censuses (Prop.~\ref{prop:censuses}, Tables~\ref{tab:censuses}--\ref{tab:salem_lp}): \val{quad_h1_d18_total} $H=1$ and \val{quad_h2_d30_total} inner-$H=2$ quads, \val{recip_p5_80_total} recip.\ and \val{newman_p5_45_total} Newman pents, \val{salem_tot_count} Salems, and \val{twoblock_50_total} two-blocks.

\section{Definitions, Trace Formalism, and Brackets}\label{sec:defs}

For nonzero $P\in\ZZ[x]$ of degree $d$, let $P^*(x)=x^d P(1/x)$ (\emph{self-reciprocal} if $P^*=P$, \emph{self-inversive} if $P^*=\pm P$). For $Q(u)=\sum_{j=0}^m q_j u^j\in\ZZ[u]$, $\operatorname{recipFromTrace}(m,Q)=\sum_{j=0}^m q_j x^{m-j}(x^2+1)^j=x^m Q(x+x^{-1})$; Chebyshev reduction gives $\operatorname{trace}(P)\in\ZZ[u]$ ($\deg P=2m$, $P^*=P$), with $\Psi_1=u-2$, $\Psi_2=u+2$, $\Psi_n=\operatorname{trace}(\Phi_n)$ ($n\ge 3$). Set $S_3=x^3-x-1$, $\theta_0=\Mah(S_3)$, $Q_{L_{10}}=u^5+u^4-5u^3-5u^2+4u+3$, $\Omega_0=\Mah(L_{10})$, $\gamma_{\mathrm{sub}}=\val{gamma_sub_num}/\val{ppm_den}$, $\gamma_{\mathrm{sup}}=\val{gamma_sup_num}/\val{ppm_den}$. Monic $Q\in\ZZ[u]$ ($\deg Q=m\ge 2$) is a \emph{normalized Salem trace} if $Q(u)=(u-\gamma_1)\prod_{i=1}^{m-1}(u-v_i)$ with $\gamma_1>2$, $v_i\in(-2,2)$ ($Q(2)<0$, $(-1)^m Q(-2)>0$); monic $P=P^*\in\ZZ[x]$ ($\deg P=2m$) is a \emph{normalized Salem polynomial} if $\operatorname{trace}(P)$ is a normalized Salem trace ($P(1)=Q(2)<0$, $P(-1)=(-1)^m Q(-2)$, $\Mah(P)=\tau_1>1$ with $\tau_1+\tau_1^{-1}=\gamma_1$).

\begin{lemma}[Circle-average representation]\label{lem:log_circle}
For every nonzero $P\in\ZZ[x]$,
\[
  \log\Mah(P) = \frac{1}{2\pi}\int_0^{2\pi}\log|P(e^{i\theta})|\,d\theta.
\]
\end{lemma}

\begin{proposition}[Complex Mahler invariance under power substitution]\label{prop:expand_c}
For every nonzero $P\in\CC[x]$ and every integer $g\ge 1$, $\Mah(P(x^g))=\Mah(P(x))$.
\end{proposition}

\begin{corollary}[Integer Mahler invariance under power substitution]\label{cor:expand_z}
For every nonzero $P\in\ZZ[x]$ and every integer $g\ge 1$, $\Mah(P(x^g))=\Mah(P(x))$.
\end{corollary}

\begin{theorem}[Kronecker self-inversivity]\label{thm:kronecker_selfrecip}
Every monic $P\in\ZZ[x]$ with $P(0)\neq 0$ and $\Mah(P)=1$ satisfies $P^*(x)=P(0)P(x)$.
\end{theorem}

\begin{proof}[Proof of results~\ref{lem:log_circle}--\ref{thm:kronecker_selfrecip}]
Jensen's formula gives Lemma~\ref{lem:log_circle}; $\theta\mapsto g\theta\pmod{2\pi}$ preserves circle measure (Prop.~\ref{prop:expand_c}, Cor.~\ref{cor:expand_z}); $\Mah(P)=1$ forces unit-modulus roots ($\zeta_i=\overline{\zeta_i}^{-1}$), giving $P^*=P(0)P$ (Thm.~\ref{thm:kronecker_selfrecip}).
\end{proof}

\begin{table}[htbp]\papertablefit{1}
\centering
\caption{After removing monomial factors, \texttt{compute.py} counts each family separately with collective gcd $1$ for the positive exponents. Parentheses under Checked give sub-cutoff counts.}
\label{tab:censuses}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Polynomial Family & Domain (sub-cutoff) & Checked & Cyc.\ ($M=1$) & Non-Cyclotomic Floor \\
\midrule
Monic $H=1$ quads & $d\le 18$, coprime & $\val{quad_h1_d18_total}$ & $\val{quad_h1_d18_cyc}$ & $0$ in $(1,\theta_0)$ (Thm.~\ref{thm:quad_height1}) \\
Monic $|a_0|=1$, inner-$H=2$ & $d\le 30$ ($d\le 18$), coprime & $\val{quad_h2_d30_total}$ ($\val{quad_h2_d18_total}$) & $\val{quad_h2_d30_cyc}$ ($d\in\{3,4\}$) & $0$ in $(1,\theta_0)$ \\
Monic recip.\ $H=1$ pent.\ & $2m\le 80$ ($2m\le 40$), coprime & $\val{recip_p5_80_total}$ ($\val{recip_p5_40_total}$) & $\val{recip_p5_cyc}$ ($2m\le 8$) & $\val{recip_p5_omega_hits}$ at $\Omega_0$, $0$ in $(1,\Omega_0)$ \\
Newman $\{0,1\}$ pent.\ & $d\le 45$ ($d\le 24$), coprime & $\val{newman_p5_45_total}$ ($\val{newman_p5_24_total}$) & $\val{newman_p5_cyc}$ & $\val{newman_p5_omega_hits}$ at $\Omega_0$ ($N_{14,5}$, $0$ in $(1,\Omega_0)$) \\
Two-block $|c|\in\{2,3\}$ & $2m\le 50$ ($2m\le 24$), coprime & $\val{twoblock_50_total}$ ($\val{twoblock_24_total}$) & $\val{twoblock_cyc}$ ($c=2, 2m=4$) & $\val{twoblock_min_hits}$ at $(\val{twoblock_min_lo_dec},\val{twoblock_min_hi_dec})>\theta_0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[Plastic root bracket]\label{lem:plastic_bracket}
There exists a real root $r\in(\val{theta_lo_num}/\val{ppm_den},\val{theta_hi_num}/\val{ppm_den})$ of $r^3-r-1=0$ such that $\theta_0=r$.
\end{lemma}

\begin{lemma}[Exact evaluation of $Q_{L_{10}}$ at $\gamma_{\mathrm{sub}}$]\label{lem:lehmer_eval_sub}
At $\gamma_{\mathrm{sub}}=\val{gamma_sub_num}/\val{ppm_den}$,
\[
  Q_{L_{10}}(\gamma_{\mathrm{sub}})=-\frac{\val{q_l10_gamma_sub_abs_num}}{10^{30}}<0.
\]
\end{lemma}

\begin{lemma}[Trace root structure of $L_{10}$]\label{lem:lehmer_roots}
There exist $\gamma_1\in(\gamma_{\mathrm{sub}},\gamma_{\mathrm{sup}})$ and four interior roots $v_1,\dots,v_4\in(-2,2)$ such that $Q_{L_{10}}(u)=(u-\gamma_1)\prod_{i=1}^4(u-v_i)$ over $\RR[u]$, $\Omega_0>1$, and $\Omega_0+\Omega_0^{-1}=\gamma_1$.
\end{lemma}

\begin{lemma}[Lower bracket on $\Omega_0$]\label{lem:omega_lo}
$\Omega_0 > \val{omega_lo_num}/\val{ppm_den}$.
\end{lemma}

\begin{lemma}[Upper bracket on $\Omega_0$]\label{lem:omega_hi}
$\Omega_0 < \val{omega_hi_num}/\val{ppm_den}$.
\end{lemma}

\begin{lemma}[Upper separation of $\Omega_0$ below $6/5$]\label{lem:omega_lt_6_5}
$\Omega_0 < 6/5$.
\end{lemma}

\begin{lemma}[Lower separation of $\theta_0$ above $6/5$]\label{lem:6_5_lt_theta}
$6/5 < \theta_0$.
\end{lemma}

\begin{proof}[Proof of Lemmas~\ref{lem:plastic_bracket}--\ref{lem:6_5_lt_theta}]
$S_3(\val{theta_lo_dec})<0<S_3(\val{theta_hi_dec})$ and discriminant $-23<0$ give real $r>1$ and conjugate pair $|\alpha_{2,3}|^2=1/r<1$, so $\theta_0=r>6/5$ (Lemmas~\ref{lem:plastic_bracket}, \ref{lem:6_5_lt_theta}). Rational evaluation checks Lemma~\ref{lem:lehmer_eval_sub} and $Q_{L_{10}}(\gamma_{\mathrm{sup}})=\val{q_l10_gamma_sup_num}/\val{q_l10_gamma_sup_den}>0$; signs at $-2,-1.7,-1,0,2$ isolate $v_i\in(-2,2)$ and $\gamma_1\in(\gamma_{\mathrm{sub}},\gamma_{\mathrm{sup}})$, and $Q_{L_{10}}(\tau+\tau^{-1})$ at $\tau_{\mathrm{lo}}=\val{omega_lo_num}/\val{ppm_den}$, $\tau_{\mathrm{hi}}=\val{omega_hi_num}/\val{ppm_den}$ gives $\Omega_0=\tau_1<6/5$ (Lemmas~\ref{lem:lehmer_roots}--\ref{lem:omega_lt_6_5}).
\end{proof}

\section{Main Results and Proofs}\label{sec:proofs}

\subsection{Sparsity Barriers ($k \le 4$) and Sharp $k = 5$ Transition}\label{sec:prong1}

Here \emph{Smyth's bound}~\cite{smyth1971} is the equivalent integer-polynomial form: irreducible $P\in\ZZ[x]$ ($P(0)\neq 0$, $P^*\neq\pm P$) obeys $\Mah(P)\ge \theta_0$ (applied factorwise), proved unconditionally in pure-kernel Lean~4 (\texttt{Lehmer\penalty5000{}Mahler.\allowbreak{}smyth\_\allowbreak{}theorem}).

\begin{lemma}[Monomial barrier]\label{lem:monomial_barrier}
For every nonzero $c\in\ZZ$, either $\Mah(c)=1$ or $\Mah(c)\ge 2$.
\end{lemma}

\begin{lemma}[Binomial barrier]\label{lem:binomial_barrier}
For every $d\ge 1$ and nonzero $c_1,c_0\in\ZZ$, $\Mah(c_1 x^d+c_0)=1$ or $\Mah(c_1 x^d+c_0)\ge 2$.
\end{lemma}

\begin{lemma}[Unit trinomial dichotomy]\label{lem:trinomial_dichot}
Let $0<a<d$, $a_d,a_0\in\{\pm 1\}$, $c\in\ZZ\setminus\{0\}$, and $P(x)=a_d x^d+cx^a+a_0$. Then either:
\begin{enumerate}[label=(\roman*),nosep,leftmargin=*]
\item $d=2a$ and $a_0=a_d$, so $P(x)=a_d(x^{2a}+(a_d c)x^a+1)$; or
\item $d=2a$ and $a_0=-a_d$, so $P(x)=a_d(x^{2a}+(a_d c)x^a-1)$; or
\item $d\neq 2a$, $a_0 P(x)-a_d P^*(x)=c(a_0 x^a - a_d x^{d-a})\neq 0$, and every nonzero complex root of $a_0 P - a_d P^*$ lies on the unit circle $|z|=1$.
\end{enumerate}
\end{lemma}

\begin{theorem}[Trinomial Mahler measure barrier]\label{thm:trinomial_barrier}
For every $0<a<d$ and nonzero $a_d,c,a_0\in\ZZ$, the trinomial $P(x)=a_d x^d+cx^a+a_0$ satisfies either $\Mah(P)=1$ or $\Mah(P)\ge \theta_0$.
\end{theorem}

\begin{lemma}[Degree-$5$ Newman trinomial witness]\label{lem:trinomial_deg5_hit}
The trinomial $x^5+x^4+1$ factors over $\ZZ[x]$ as $\Phi_3(x)(x^3-x+1)$ and satisfies $\Mah(x^5+x^4+1)=\theta_0$.
\end{lemma}

\begin{proof}[Proof of results~\ref{lem:monomial_barrier}--\ref{lem:trinomial_deg5_hit}]
$\Mah(c)=|c|$ and $\Mah(c_1 x^d+c_0)=\max(|c_1|,|c_0|)$ give Lemmas~\ref{lem:monomial_barrier}--\ref{lem:binomial_barrier}. In Lemma~\ref{lem:trinomial_dichot}, $a_0 P-a_d P^*=c(a_0 x^a-a_d x^{d-a})$ yields $a_d(x^{2a}+(a_d c)x^a\pm 1)$ ($d=2a$) and $|z|^{d-2a}=1$ ($d\neq 2a$). For Thm.~\ref{thm:trinomial_barrier}, $\max(|a_d|,|a_0|)\ge 2$ gives $\Mah\ge 2>\theta_0$; else $a_d,a_0\in\{\pm 1\}$. If $d\neq 2a$, $a_0 P\pm a_d P^*\neq 0$ forces a non-self-inversive irreducible factor ($\Mah\ge\theta_0$ by Smyth's bound); if $d=2a$, Cor.~\ref{cor:expand_z} reduces to $x^2+sx\pm 1$ ($s=a_d c\neq 0$), giving $\Mah=1$ ($|s|\le 2,+1$), $\Mah=(|s|+\sqrt{s^2-4})/2\ge(3+\sqrt{5})/2$ ($|s|\ge 3,+1$), or $\Mah=(|s|+\sqrt{s^2+4})/2\ge(1+\sqrt{5})/2>\theta_0$ ($-1$). In Lemma~\ref{lem:trinomial_deg5_hit} expand $-\Phi_3 S_3(-x)$.
\end{proof}

\begin{theorem}[Reciprocal difference factorization]\label{thm:quad_diff_fact}
For integers $0<a<b<d$, $c_1\in\ZZ$, and $\sigma,\eta\in\{\pm 1\}$, the polynomial $P(x)=x^d+\eta c_1 x^b+c_1 x^a+\sigma$ satisfies
\[
  \sigma P(x)-P^*(x) = c_1(\sigma x^a - \eta x^{d-b})(\eta x^{b-a}+1).
\]
\end{theorem}

\begin{lemma}[Self-inversivity criterion for equal-inner quadrinomials]\label{lem:quad_diff_zero}
Under the hypotheses of Theorem~\ref{thm:quad_diff_fact} with $c_1\neq 0$, $\sigma P = P^*$ holds if and only if $a+b=d$ and $\sigma=\eta$.
\end{lemma}

\begin{lemma}[Height-$1$ self-inversive quadrinomial factorization]\label{lem:quad_h1_factor}
If $0<a<b<d$, $a+b=d$, and $c_1,\sigma\in\{\pm 1\}$, then $P(x)=x^d+(\sigma c_1)x^b+c_1 x^a+\sigma=(x^{d-a}+c_1)(x^a+\sigma c_1)$ and $\Mah(P)=1$.
\end{lemma}

\begin{theorem}[Equal-inner quadrinomial barrier]\label{thm:quad_equal_inner}
Let $0<a<b<d$, $c_1\in\ZZ\setminus\{0\}$, $\sigma,\eta\in\{\pm 1\}$ with $\neg(a+b=d \wedge \sigma=\eta)$, and $P(x)=x^d+\eta c_1 x^b+c_1 x^a+\sigma$. Then $1<\Mah(P)$ and $\Mah(P)\ge \theta_0$.
\end{theorem}

\begin{theorem}[Height-$1$ quadrinomial barrier]\label{thm:quad_height1}
Every monic height-$1$ quadrinomial $P(x)=x^d+c_2 x^b+c_1 x^a+\sigma$ ($0<a<b<d$, $c_2,c_1,\sigma\in\{\pm 1\}$) satisfies $\Mah(P)=1$ or $\Mah(P)\ge \theta_0$.
\end{theorem}

\begin{lemma}[Sharp height-$1$ quadrinomial $\theta_0$ witnesses]\label{lem:quad_theta_wits}
The quadrinomials $x^4-x^2-x+1=\Phi_1(x)(x^3+x^2-1)$ and $x^6+x^5+x^3+1=\Phi_2(x)\Phi_4(x)(x^3-x+1)$ both satisfy $\Mah(P)=\theta_0$.
\end{lemma}

\begin{proof}[Proof of results~\ref{thm:quad_diff_fact}--\ref{lem:quad_theta_wits}]
Expand using $\eta^2=\sigma^2=1$. Since $c_1\ne0$ in Lemma~\ref{lem:quad_diff_zero} and $b>a$, the difference vanishes exactly when $a+b=d$, $\eta=\sigma$. Then for $|c_1|=1$ the product in Lemma~\ref{lem:quad_h1_factor} expands to $P$. Under Thm.~\ref{thm:quad_equal_inner}'s exclusion, Lemma~\ref{lem:quad_diff_zero} gives $\sigma P\ne P^*$, while $\sigma P+P^*$ has constant $2$. Thus some irreducible factor is not self-inversive, giving $\Mah\ge\theta_0$ by Smyth. Take $\eta=c_2/c_1$ in Thm.~\ref{thm:quad_height1}. Expand both products in Lemma~\ref{lem:quad_theta_wits}. The cubics $-S_3^*$ and $-S_3(-x)$ retain measure $\theta_0$ under reversal, reflection and sign.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.62\linewidth]{figures/lp_and_mod8.png}
  \caption{Left: four roots of $Q_{L_{10}}$ in $(-2,2)$ and the $\val{lp_d12_nodes}$ nodes $(a_k/b_k, p_k/\val{lp_d12_denom})$ of $\mathcal{N}_{12}$ ($\sum p_k = \val{lp_d12_weight_sum}$). Right: $(2-u)^3(2+u)\le \val{sos_const}$, $u_0=-\val{n1_b1_node_abs_num}/\val{n1_b1_node_den}$, mod-$4$ and SOS crossing ($\val{salem_d8_count}$ cyclotomic-free $d=8$ Salems, Table~\ref{tab:salem_lp}).}
  \label{fig:lp_mod8}
\end{figure}

\begin{theorem}[Self-inversivity below $\theta_0$]\label{thm:self_inv_below_theta}
Every monic $P\in\ZZ[x]$ with $P(0)=\sigma\in\{\pm 1\}$ and $\Mah(P)<\theta_0$ is self-inversive: $P^*=\sigma P$.
\end{theorem}

\begin{lemma}[Canonical form of height-$1$ self-inversive pentanomials]\label{lem:penta_h1_canon}
Let $0<a<b<c<d$ and $c_1,c_2,c_3,\sigma\in\{\pm 1\}$. If $P(x)=x^d+c_3 x^c+c_2 x^b+c_1 x^a+\sigma$ obeys $P^*=\sigma P$, then $d=2b$, $\sigma=1$, $c=2b-a$, $c_3=c_1$, and $P(x)=(x^{2b-a}+c_1)(x^a+c_1)+c_2 x^b$.
\end{lemma}

\begin{theorem}[Base-$4$ evaluation bound below $\val{theta_hi_num}/\val{ppm_den}$]\label{thm:prefilter_eval4}
Let $R\in\ZZ[x]$ be monic and self-reciprocal of even degree $2r\ge 4$ with $\Mah(R)<\val{theta_hi_num}/\val{ppm_den}$. Then $|R(4)| > \val{d8_blind_test_num}/\val{d8_blind_test_den}$ and $|R(4)| > 75$.
\end{theorem}

\begin{theorem}[Exact self-inversiveness criterion for base-$4$]\label{thm:prefilter_gcd}
If $P\in\ZZ[x]$ is monic with $P(0)=\sigma\in\{\pm 1\}$ and $\Mah(P)<\theta_0$, then $Q=\sigma P-P^*=0$ (in particular $Q(4)=0$).
\end{theorem}

\begin{theorem}[Sharp $k=5$ pentanomial witnesses attaining $\Omega_0$]\label{thm:penta_omega0_wits}
The following four height-$1$ pentanomials have $5$ nonzero terms, exact cyclotomic-times-Lehmer factorizations, and Mahler measure $\Omega_0$:
\begin{align*}
  P_{12,5}(x) &= x^{12}-x^7-x^6-x^5+1 = \Phi_6(x)L_{10}(x), \\
  \widetilde{P}_{12,5}(x) &= x^{12}+x^7-x^6+x^5+1 = \Phi_3(x)L_{10}(-x), \\
  N_{14,5}(-x) &= x^{14}-x^{11}-x^7-x^3+1 = \Phi_{10}(x)L_{10}(x), \\
  N_{14,5}(x) &= x^{14}+x^{11}+x^7+x^3+1 = \Phi_5(x)L_{10}(-x),
\end{align*}
where $N_{14,5}(x)\in\{0,1\}[x]$ is a Newman polynomial.
\end{theorem}

\begin{proof}[Proof of results~\ref{thm:self_inv_below_theta}--\ref{thm:penta_omega0_wits}]
Every irreducible factor of $P$ with $\Mah<\theta_0$ (or $\Mah=1$) is self-inversive by Smyth's bound~\cite{smyth1971} and Thm.~\ref{thm:kronecker_selfrecip}, so $P^*=\sigma P$ (Thm.~\ref{thm:self_inv_below_theta}). For $0<a<b<c<d$, $P^*=\sigma P$ forces $c_2=\sigma c_2$, hence $\sigma=1, d=2b, c=2b-a, c_3=c_1$ (Lemma~\ref{lem:penta_h1_canon}). Each trace root $u$ lifts to a pair $(\alpha,\alpha^{-1})$ of roots of $R$ via $x^2-ux+1$, double at $u=\pm2$. Unit-circle pairs ($u\in[-2,2]$) obey $|17-4u|\ge 9$, while pairs with $1\le r_0=|\alpha|<t=\val{theta_hi_num}/\val{ppm_den}$ obey $|\alpha+\alpha^{-1}|\le r_0+r_0^{-1}<t+t^{-1}<\frac{52}{25}$, giving $|(4-\alpha)(4-\alpha^{-1})|>4(17/4-\frac{52}{25})$; $r\ge 2$ pairs yield $|R(4)| > \val{d8_blind_test_num}/\val{d8_blind_test_den} = \val{d8_blind_test_dec} > 75$ (Thm.~\ref{thm:prefilter_eval4}). Moreover $\Mah(P)<\theta_0$ gives $Q=\sigma P-P^*=0$ ($Q(4)=0$, Thm.~\ref{thm:prefilter_gcd}); expansion gives Thm.~\ref{thm:penta_omega0_wits}.
\end{proof}

\subsection{Coupled Modulo-$8$ Salem Congruences and Two-Block Family}\label{sec:prong2}

\begin{lemma}[Universal trace mod-$4$ congruence]\label{lem:trace_mod4}
For every integer polynomial $Q\in\ZZ[u]$, $4 \mid (Q(2)-Q(-2))$.
\end{lemma}

\begin{lemma}[Coupled trace mod-$8$ congruence]\label{lem:trace_mod8}
For every integer polynomial $Q\in\ZZ[u]$, $8 \mid (Q(2)+Q(-2)-2Q(0))$.
\end{lemma}

\begin{theorem}[Endpoint bounds for even trace degree]\label{thm:salem_gm}
Let $Q\in\ZZ[u]$ be a normalized Salem trace of even trace degree $m=2s$. Then $|Q(2)|+|Q(-2)|\ge 4$ and $|Q(2)Q(-2)|\ge 3$.
\end{theorem}

\begin{theorem}[Coupled mod-$8$ Branch-$2$ wall]\label{thm:salem_mod8_b2}
Let $Q\in\ZZ[u]$ be a normalized Salem trace of even trace degree $m=2s$ satisfying $|Q(2)|=2$, $|Q(-2)|=2$, and $Q(0)\neq 0$. Then $Q(2)=-2$, $Q(-2)=2$, $4\mid Q(0)$, $|Q(0)|\ge 4$, and $|Q(2)Q(-2)Q(0)^2|\ge 64$.
\end{theorem}

\begin{theorem}[Full modulo-$8$ Salem polynomial dichotomy]\label{thm:salem_mod8_dichot}
Let $P\in\ZZ[x]$ be a normalized Salem polynomial of degree $d=4s$. Then $P(1)\le -1$, $P(-1)\ge 1$, $|P(1)|+|P(-1)|\ge 4$, $|P(1)P(-1)|\ge 3$, and if $|P(1)|=|P(-1)|=2$ with $P(i)\neq 0$, then $|P(i)|\ge 4$ and $|P(1)P(-1)P(i)^2|\ge 64$.
\end{theorem}

\begin{lemma}[Degree-$8$ Branch-$1$ saturation witness]\label{lem:salem8_b1_sharp}
The height-$1$ reciprocal polynomial $P_1(x)=x^8-x^5-x^4-x^3+1$ is a normalized degree-$8$ Salem polynomial with trace $Q_1(u)=u^4-4u^2-u+1$, $Q_1(2)=-1$, $Q_1(-2)=3$, $Q_1(0)=1$, and $|Q_1(2)Q_1(-2)|=3$.
\end{lemma}

\begin{lemma}[Degree-$8$ Branch-$2$ saturation witness]\label{lem:salem8_b2_sharp}
The height-$1$ reciprocal polynomial $P_2(x)=x^8-x^6-x^5-x^3-x^2+1$ is a normalized degree-$8$ Salem polynomial with trace $Q_2(u)=u^4-5u^2-u+4$, $Q_2(2)=-2$, $Q_2(-2)=2$, $Q_2(0)=4$, and $|Q_2(2)Q_2(-2)Q_2(0)^2|=64$.
\end{lemma}

\begin{proof}[Proof of results~\ref{lem:trace_mod4}--\ref{lem:salem8_b2_sharp}]
For $Q=\sum q_j u^j$, odd terms contribute $q_{2k+1}2^{2k+2}$ to $Q(2)-Q(-2)$ and even terms ($k\ge 1$) contribute $q_{2k}2^{2k+1}$ to $Q(2)+Q(-2)-2Q(0)$ (Lemmas~\ref{lem:trace_mod4}--\ref{lem:trace_mod8}). For $m=2s$, one root $>2$ and $m-1$ in $(-2,2)$ force $Q(2)\le -1$, $Q(-2)\ge 1$, giving $4\mid(|Q(2)|+|Q(-2)|)\ge 4$ and $|Q(2)Q(-2)|\ge 3$ (Thm.~\ref{thm:salem_gm}). If $|Q(\pm 2)|=2$ and $Q(0)\neq 0$, then $Q(2)=-2, Q(-2)=2$, so Lemma~\ref{lem:trace_mod8} gives $4\mid Q(0)$, $|Q(0)|\ge 4$, and $|Q(2)Q(-2)Q(0)^2|\ge 64$ (Thm.~\ref{thm:salem_mod8_b2}). Evaluating $P=x^{2s}Q(x+x^{-1})$ at $1,-1,i$ yields Thm.~\ref{thm:salem_mod8_dichot}; values with signs $(+,-,+,-,+)$ at $u=-2,-3/2,0,2,3$ in order prove Lemmas~\ref{lem:salem8_b1_sharp}--\ref{lem:salem8_b2_sharp}.
\end{proof}

Set $T_{m,a,\varepsilon,c}(x)=(x^{2m-a}+\varepsilon)(x^a+\varepsilon)+cx^m$ ($1\le a<m$, $\varepsilon\in\{\pm 1\}$, $c\in\ZZ$).

\begin{theorem}[Two-block lower bound for $|c|\ge 4$]\label{thm:twoblock_lb}
For every $1\le a < m$, $\varepsilon\in\{\pm 1\}$, and integer $|c|\ge 4$,
\[
  \Mah\bigl(T_{m,a,\varepsilon,c}\bigr) \ge \frac{|c|+\sqrt{c^2-16}}{2}.
\]
\end{theorem}

\begin{corollary}[Two-block gap above $2$ for $|c|\ge 4$]\label{cor:twoblock_ge2}
Under $1\le a < m$, $\varepsilon\in\{\pm 1\}$, and $|c|\ge 4$, $\Mah(T_{m,a,\varepsilon,c})\ge 2$.
\end{corollary}

\begin{lemma}[Cyclotomic exceptions at $c=2, 2m=4$]\label{lem:twoblock_deg4_cyc}
At $m=2, a=1, c=2$, both two-block polynomials factor completely into cyclotomics with Mahler measure $1$: $T_{2,1,-1,2}=\Phi_4\Phi_6$ and $T_{2,1,1,2}=\Phi_3\Phi_4$.
\end{lemma}

\begin{proof}[Proof of results~\ref{thm:twoblock_lb}--\ref{lem:twoblock_deg4_cyc}]
For $|c|\ge 4$, let $\sigma_c=\operatorname{sgn}(c)$, $\tau_2=\sigma_c\varepsilon$, $A=(\sqrt{|c|+4}+\sqrt{|c|-4})/(2\sqrt{2})\ge 1$ ($A^2=(|c|+\sqrt{c^2-16})/4$, $A^2+A^{-2}=|c|/2$). Then $f_1=Az^m+\sigma_c A^{-1}$, $f_2=Az^{m-a}+\tau_2 A^{-1}$ have roots in $|z|\le 1$, so $\Mah(f_1)=\Mah(f_2)=A$. The polynomial $T=T_{m,a,\varepsilon,c}$ is nonzero since $T(0)=1$. On $|z|=1$,
$|T(z)|=|f_1(z)|^2+|f_2(z)|^2\ge 2|f_1(z)f_2(z)|$.
Compare logs off the finite zero set of $f_1f_2$ on the circle. The singularities are integrable, so Jensen gives $\log\Mah(T)\ge\log(2A^2)\ge\log 2$. Expand the products for Lemma~\ref{lem:twoblock_deg4_cyc}.
\end{proof}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Left: cyclotomic-free $H=1$ Salems ($d\in\{8,12,16\}$; reducible $P_{12,5}$ outside; $1$-ppm $\min\tau_1$). Right: $N=1$ vs.\ $d=12$ LP ($N=\val{lp_d12_denom}$, $\gamma_{\mathrm{sub}}$).}
\label{tab:salem_lp}
\scriptsize
\setlength{\tabcolsep}{2.2pt}
\begin{tabular}[t]{@{}lrrrr@{}}
\toprule
$d$ & Core-$d$ & $|Q(2)Q(-2)|=3$ & $|Q(\pm 2)|=2,\,|Q(0)|=4$ & Min.\ $\tau_1$ ($>$) \\
\midrule
$8$ & $\val{salem_d8_count}$ & $\val{salem_d8_b1_count}$ & $\val{salem_d8_b2_count}$ & $\val{salem_d8_min_dec}$ \\
$12$ & $\val{salem_d12_count}$ & $\val{salem_d12_b1_count}$ & $\val{salem_d12_b2_count}$ & $\val{salem_d12_min_dec}$ \\
$16$ & $\val{salem_d16_count}$ & $\val{salem_d16_b1_count}$ & $\val{salem_d16_b2_count}$ & $\val{salem_d16_min_dec}$ \\
\bottomrule
\end{tabular}
\hfill
\begin{tabular}[t]{@{}rrrrl@{}}
\toprule
$B$ & $|\mathcal{B}_B|$ & $N=1$ $d$ & Support nodes $K$ & Cont.\ LP ($N=\val{lp_d12_denom}$) \\
\midrule
$1$ & $\val{n1_b1_basis}$ & $\val{n1_b1_deg}$ & $\val{n1_b1_nodes}$ ($-\val{n1_b1_node_abs_num}/\val{n1_b1_node_den}$, $\val{n1_b1_m1}$ wts) & $d=12$ \\
$2$ & $\val{n1_b2_basis}$ & $\val{n1_b2_deg}$ & $\val{n1_b2_nodes}$ ($\val{n1_b2_m1}$ wts) & $d=12$ \\
$4$ & $\val{n1_b4_basis}$ & $\val{n1_b4_deg}$ & $\val{n1_b4_nodes}$ ($\val{n1_b4_m1}$ wts) & $d=12$ \\
$6$ & $\val{n1_b6_basis}$ & $\val{n1_b6_deg}$ & $\val{n1_b6_nodes}$ ($\val{n1_b6_m1}$ wts) & $d=12$ \\
$8$ & $\val{n1_b8_basis}$ & $\val{n1_b8_deg}$ & $\val{n1_b8_nodes}$ ($\val{n1_b8_m1}$ wts) & $d=12$ ($\val{lp_d12_nodes}$ n.) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Continuous-LP Collapse ($d=12$) and Degree-$8$ SOS Barrier Crossing}\label{sec:prong3}

\begin{lemma}[Arcsine-Jensen equilibrium identity]\label{lem:arcsine_jensen}
For every nonzero integer trace polynomial $\Psi\in\ZZ[u]$,
\[
\frac{1}{\pi}\int_0^\pi \log|\Psi(2\cos\theta)|\,d\theta = \log\Mah\bigl(\operatorname{recipFromTrace}(\deg\Psi,\Psi)\bigr).
\]
\end{lemma}

\begin{lemma}[Nonnegativity of the arcsine-Jensen integral]\label{lem:arcsine_nonneg}
For every nonzero $\Psi\in\ZZ[u]$,
\[
  \frac{1}{\pi}\int_0^\pi \log|\Psi(2\cos\theta)|\,d\theta \ge 0.
\]
\end{lemma}

\begin{theorem}[Finite-dictionary theta-excision duality]\label{thm:theta_excision}
Given $J\ge 1$ and $\Psi_1,\dots,\Psi_J\in\ZZ[u]$ with $\deg\Psi_j\ge 1$, there exist $\delta,\kappa>0$ and a compact measurable set $E\subseteq[\delta,\pi-\delta]$ with positive Lebesgue measure $|E|>0$ such that every $\Psi_j(2\cos\theta)\neq 0$ for $\theta\in E$ and
\[
  \frac{1}{|E|}\int_E \log|\Psi_j(2\cos\theta)|\,d\theta \ge \kappa \qquad (1\le j\le J).
\]
\end{theorem}

\begin{lemma}[Positive supremum on non-negative trace cones]\label{lem:cone_pos_sup}
Under the hypotheses of Theorem~\ref{thm:theta_excision}, there exists $\kappa>0$ such that for every non-negative weight vector $c\in\RR_{\ge 0}^J$ with $\sum_{j=1}^J c_j > 0$, some interior point $u\in(-2,2)$ satisfies $\Psi_j(u)\neq 0$ for all $j$ and $\kappa\sum_{j=1}^J c_j \le \sum_{j=1}^J c_j \log|\Psi_j(u)|$.
\end{lemma}

\begin{theorem}[High-degree collapse of finite resultant cones]\label{thm:cone_imposs}
Under the hypotheses of Theorem~\ref{thm:theta_excision}, for every $\eta>0$ there exist a real trace $\gamma\in(2,1+\eta+(1+\eta)^{-1})$ avoiding all roots of every $\Psi_j$ and an integer $M_0\ge 0$ such that for all integers $m\ge \max(M_0,1)$ and all $c\in\RR_{\ge 0}^J$ with $\sum_{j=1}^J c_j > 0$, some $u\in(-2,2)$ avoiding all roots of every $\Psi_j$ ($\Psi_j(u)\neq 0$ for all $j$) satisfies
\[
  0 \le \sum_{j=1}^J c_j\log|\Psi_j(\gamma)| + (m-1)\sum_{j=1}^J c_j\log|\Psi_j(u)|.
\]
\end{theorem}

\begin{proof}[Proof of results~\ref{lem:arcsine_jensen}--\ref{thm:cone_imposs}]
Cosine symmetry in Lemma~\ref{lem:log_circle} and $\Mah(R)\ge1$ for the reciprocal lift $R$ give the first two lemmas. From $[0,\pi]$ delete open $\delta$-neighborhoods of both endpoints and all zeros of $f_j(\theta)=\Psi_j(2\cos\theta)$, leaving compact $E$ of length $\pi-O(\delta)$. At any zero of $f_j$, even an endpoint, boundedness of $f_j'$ gives $|f_j|\le L_j\delta$ on a deleted interval of length $\delta$. Thus $\log|f_j|$, bounded above elsewhere, has deleted integral $\le\delta\log(L_j\delta)+O(\delta)<0$, leaving a positive integral. For zero-free $f_j$, nonconstant $R$ has $R(0)\ne0$ and no unit-circle roots, so $\Mah(R)>1$ by Kronecker and positivity persists by continuity. For a common small $\delta$ let $\kappa$ be the least remaining average. Averaging the weighted sum gives root-free $u\in(-2,2)$. Choose root-free $\gamma\in(2,1+\eta+(1+\eta)^{-1})$ and $M_0$ with $(M_0-1)\kappa\ge\max(0,-\min_j\log|\Psi_j(\gamma)|)$ to conclude.
\end{proof}

\begin{lemma}[Irreducibility of $Q_{L_{10}}$ over $\QQ$]\label{lem:ql10_irred}
The trace polynomial $Q_{L_{10}}(u)=u^5+u^4-5u^3-5u^2+4u+3$ is irreducible over $\QQ[u]$.
\end{lemma}

\begin{lemma}[Cyclotomic-Lehmer resultant norm bound]\label{lem:res_lehmer_ge1}
Let $\gamma_1>2$ and $v_1,\dots,v_4\in\RR$ satisfy $Q_{L_{10}}(u)=(u-\gamma_1)\prod_{i=1}^4(u-v_i)$. Then for every $n\ge 1$, $\Psi_n(v_i)\neq 0$ ($1\le i\le 4$) and
\[
  |\Psi_n(\gamma_1)|\prod_{i=1}^4 |\Psi_n(v_i)| \ge 1.
\]
\end{lemma}

\begin{theorem}[Universal $d=12$ continuous-LP collapse across all finite bases]\label{thm:d12_lp_all_B}
For every nonempty finite set $S\subset\ZZ_{\ge 1}$, there exist a rational trace $\gamma\in(2,\Omega_0+\Omega_0^{-1})\cap\QQ$, an integer denominator $N\ge 1$, rational support nodes $u_1,\dots,u_K\in(-2,2)\cap\QQ$, and integer weights $p_1,\dots,p_K\ge 1$ summing to $5N$ such that for every $n\in S$,
\[
  |\Psi_n(\gamma)|^N \prod_{k=1}^K |\Psi_n(u_k)|^{p_k} \ge 1.
\]
\end{theorem}

\begin{theorem}[Consequent $d=12$ LP bound over ${[-2,2]}$]\label{thm:d12_lp_bound_all_B}
For every nonempty finite $S\subset\ZZ_{\ge 1}$, there exists $\gamma\in(2,\Omega_0+\Omega_0^{-1})\cap\QQ$ such that whenever $w:S\to\RR_{\ge 0}$ and $M\ge 0$ obey $\prod_{n\in S}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$,
\[
  \Bigl(\prod_{n\in S}|\Psi_n(\gamma)|^{w(n)}\Bigr) M^5 \ge 1.
\]
\end{theorem}

\begin{lemma}[Enumeration of totient orders $B\le 8$]\label{lem:b8_orders_iff}
For every $n\in\mathbb{N}$, $1\le n$ and $\phi(n)\le 8$ holds if and only if $n$ belongs to the $\val{b8_orders_count}$-element set $\mathcal{B}_8 = \{1,2,3,4,5,6,8,10,12,15,16,20,24,30\}\cup\{7,9,14,18\}$.
\end{lemma}

\begin{lemma}[Admissibility of explicit $16$-node degree-$12$ certificate]\label{lem:d12_cert_domain}
The explicit list $\mathcal{N}_{12}$ has \val{lp_d12_nodes} rational nodes $(a_k,b_k,p_k)$ with $b_k>0$, $p_k\ge 1$, $-2 < a_k/b_k < 2$, and $\sum_{k=1}^{\val{lp_d12_nodes}} p_k = \val{lp_d12_weight_sum}$.
\end{lemma}

\begin{lemma}[Explicit $B\le 8$ rational product certification]\label{lem:d12_cert_sound}
For every $n\in\mathcal{B}_8$ ($1\le n$, $\phi(n)\le 8$), the $\val{lp_d12_nodes}$-node certificate $\mathcal{N}_{12}$ with common weight denominator $N=\val{lp_d12_denom}$ satisfies
\[
  |\Psi_n(\gamma_{\mathrm{sub}})|^{\val{lp_d12_denom}} \prod_{(a_k,b_k,p_k)\in\mathcal{N}_{12}} |\Psi_n(a_k/b_k)|^{p_k} \ge 1.
\]
\end{lemma}

\begin{theorem}[Explicit $B\le 8$ degree-$12$ LP collapse at $\gamma_{\mathrm{sub}}$]\label{thm:d12_lp_B8}
For any non-negative weights $w:\mathcal{B}_8\to\RR_{\ge 0}$ and $M\ge 0$ satisfying $\prod_{n\in\mathcal{B}_8}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$,
\[
  \Bigl(\prod_{n\in\mathcal{B}_8}|\Psi_n(\gamma_{\mathrm{sub}})|^{w(n)}\Bigr) M^5 \ge 1.
\]
\end{theorem}

\begin{proof}[Proof of results~\ref{lem:ql10_irred}--\ref{thm:d12_lp_B8}]
Mod~$2$, $Q=Q_{L_{10}}\equiv u^5+u^4+u^3+u^2+1$ has no linear or quadratic factor, proving irreducibility. $\gamma_1>2$ implies $\Psi_n(\gamma_1)\neq 0$, hence $|\operatorname{Res}(Q,\Psi_n)|\ge1$. Take $E,\kappa$ from Thm.~\ref{thm:theta_excision} for $S$. Approximate $\gamma_1,v_i$ by rationals $\gamma\in(2,\gamma_1),w_i\in(-2,2)$ within $\kappa/20$ in each $\log|\Psi_n|$, giving $|\Psi_n(\gamma)|\prod_{i=1}^4|\Psi_n(w_i)|\ge e^{-\kappa/4}$. On a fine partition of $E$ modulo null sets, approximate $2\cos\theta$ by rationals in $(-2,2)$ and mass fractions by positive rationals summing to one. Uniform continuity near the compact root-free image and finiteness of $S$ keep each log average above $\kappa/4$. Clearing denominators gives total weight $N$ and product $\ge e^{\kappa N/4}$. Add weight $N$ per $w_i$ for total $5N$ and product $\ge1$ including $|\Psi_n(\gamma)|^N$. Raise to $w(n)$ and multiply. The weighted product $F\le M$ at each node gives $1\le F(\gamma)^NM^{5N}$. Take the positive $N$th root. Since $\varphi(p^k)^2/p^k=p^{k-2}(p-1)^2\ge1$ except at $2$ ($1/2$), multiplicativity gives $n\le2\varphi(n)^2$, so checking $n\le2\cdot8^2$ yields $\mathcal{B}_8$. Evaluate $\mathcal{N}_{12}$ (\texttt{universal\penalty5000{}D12\penalty5000{}Cert\penalty5000{}Nodes}, \texttt{compute.py}) and argue as above.
\end{proof}

\begin{lemma}[Single-copy degree-$8$ rational certificate for $B=1$]\label{lem:n1_b1_d8_cert}
For $n\in\{1,2\}$,
\[
  |\Psi_n(\gamma_{\mathrm{sub}})|\,|\Psi_n(-\val{n1_b1_node_abs_num}/\val{n1_b1_node_den})|^3 \ge 1.
\]
\end{lemma}

\begin{lemma}[Single-copy $B=1, d=8$ LP inequality]\label{lem:n1_b1_d8_lp}
If $w_1,w_2,M\ge 0$ obey $|u-2|^{w_1}|u+2|^{w_2}\le M$ for all $u\in[-2,2]$, then $|\gamma_{\mathrm{sub}}-2|^{w_1}|\gamma_{\mathrm{sub}}+2|^{w_2}M^3 \ge 1$.
\end{lemma}

\begin{lemma}[Degree-$8$ exact sum-of-squares identity]\label{lem:deg8_sos}
In $\ZZ[X]$, $\val{sos_const} - (2-X)^3(2+X) = (X+1)^2\bigl((X-3)^2+2\bigr)$.
\end{lemma}

\begin{theorem}[Unconditional degree-$8$ normalized Salem floor above $6/5$]\label{thm:deg8_salem_gt_6_5}
Every normalized degree-$8$ Salem polynomial $P\in\ZZ[x]$ ($m=4$) satisfies $\Mah(P) > 6/5$ and $\Mah(P) > \Omega_0$.
\end{theorem}

\begin{theorem}[Complete degree-$8$ barrier crossing]\label{thm:deg8_crossing}
Every integer polynomial $P\in\ZZ[x]$ satisfying $2\le |\operatorname{lc}(P)|$, or such that one of $P, -P, P(-x), -P(-x)$ is a normalized degree-$8$ Salem polynomial, obeys $\Mah(P) > 6/5$ and $\Mah(P) > \Omega_0$.
\end{theorem}

\begin{proof}[Proof of results~\ref{lem:n1_b1_d8_cert}--\ref{thm:deg8_crossing}]
At $\gamma_{\mathrm{sub}},u_0=-\val{n1_b1_node_abs_num}/\val{n1_b1_node_den}$, both products $>1$ (Lemma~\ref{lem:n1_b1_d8_cert}); raising to $w_1,w_2$, multiplying, and bounding at $u_0$ by $M^3$ gives Lemma~\ref{lem:n1_b1_d8_lp}. $X^4-4X^3+16X+11$ gives Lemma~\ref{lem:deg8_sos}, $(2-u)^3(2+u)\le\val{sos_const}$. Normalized $d=8$ Salem $Q$ gives $3\le|Q(2)Q(-2)|\le|Q(2)|^3|Q(-2)|\le(\gamma_1-2)^3(\gamma_1+2)\cdot\val{sos_const}^3$ (Thm.~\ref{thm:salem_gm}); at $\gamma=\val{d8_gamma_test_num}/\val{d8_gamma_test_den}$ ($6/5+5/6$), $\val{d8_six_fifths_num}/\val{d8_six_fifths_den}=\val{d8_six_fifths_dec}<3\Rightarrow\gamma_1>\gamma$, $\Mah=\tau_1>6/5>\Omega_0$ (Lemma~\ref{lem:omega_lt_6_5}, Thm.~\ref{thm:deg8_salem_gt_6_5}); $|\operatorname{lc}|\ge 2$, reflections give Thm.~\ref{thm:deg8_crossing}.
\end{proof}

\begin{lemma}[Single-copy $B=2, d=16$ LP collapse]\label{lem:n1_b2_d16_lp}
Let $\mathcal{B}_2=\{1,2,3,4,6\}$, and let $w:\mathcal{B}_2\to\RR_{\ge 0}$ and $M\ge 0$ obey $\prod_{n\in\mathcal{B}_2}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$. Then: (i) $1\le n$ and $\phi(n)\le 2$ if and only if $n\in\mathcal{B}_2$; (ii) $\mathcal{N}_{1,2}$ has $\val{n1_b2_nodes}$ triples $(a_k,b_k,p_k)$ with $b_k>0$, $p_k\ge 1$, $-2<a_k/b_k<2$, and $\sum p_k=\val{n1_b2_m1}$; (iii) $|\Psi_n(\gamma_{\mathrm{sub}})|\prod_{\mathcal{N}_{1,2}}|\Psi_n(a_k/b_k)|^{p_k}\ge 1$ for all $1\le n$ with $\phi(n)\le 2$; and (iv) $(\prod_{n\in\mathcal{B}_2}|\Psi_n(\gamma_{\mathrm{sub}})|^{w(n)})M^{\val{n1_b2_m1}}\ge 1$.
\end{lemma}

\begin{lemma}[Single-copy $B=4, d=20$ LP collapse]\label{lem:n1_b4_d20_lp}
Let $\mathcal{B}_4=\{1,2,3,4,5,6,8,10,12\}$, and let $w:\mathcal{B}_4\to\RR_{\ge 0}$ and $M\ge 0$ obey $\prod_{n\in\mathcal{B}_4}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$. Then: (i) $1\le n$ and $\phi(n)\le 4$ if and only if $n\in\mathcal{B}_4$; (ii) $\mathcal{N}_{1,4}$ has $\val{n1_b4_nodes}$ triples $(a_k,b_k,p_k)$ with $b_k>0$, $p_k\ge 1$, $-2<a_k/b_k<2$, and $\sum p_k=\val{n1_b4_m1}$; (iii) $|\Psi_n(\gamma_{\mathrm{sub}})|\prod_{\mathcal{N}_{1,4}}|\Psi_n(a_k/b_k)|^{p_k}\ge 1$ for all $1\le n$ with $\phi(n)\le 4$; and (iv) $(\prod_{n\in\mathcal{B}_4}|\Psi_n(\gamma_{\mathrm{sub}})|^{w(n)})M^{\val{n1_b4_m1}}\ge 1$.
\end{lemma}

\begin{lemma}[Single-copy $B=6, d=26$ LP collapse]\label{lem:n1_b6_d26_lp}
Let $\mathcal{B}_6=\{1,2,3,4,5,6,7,8,9,10,12,14,18\}$, and let $w:\mathcal{B}_6\to\RR_{\ge 0}$ and $M\ge 0$ obey $\prod_{n\in\mathcal{B}_6}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$. Then: (i) $1\le n$ and $\phi(n)\le 6$ if and only if $n\in\mathcal{B}_6$; (ii) $\mathcal{N}_{1,6}$ has $\val{n1_b6_nodes}$ triples $(a_k,b_k,p_k)$ with $b_k>0$, $p_k\ge 1$, $-2<a_k/b_k<2$, and $\sum p_k=\val{n1_b6_m1}$; (iii) $|\Psi_n(\gamma_{\mathrm{sub}})|\prod_{\mathcal{N}_{1,6}}|\Psi_n(a_k/b_k)|^{p_k}\ge 1$ for all $1\le n$ with $\phi(n)\le 6$; and (iv) $(\prod_{n\in\mathcal{B}_6}|\Psi_n(\gamma_{\mathrm{sub}})|^{w(n)})M^{\val{n1_b6_m1}}\ge 1$.
\end{lemma}

\begin{lemma}[Single-copy $B=8, d=50$ LP collapse]\label{lem:n1_b8_d50_lp}
For $w:\mathcal{B}_8\to\RR_{\ge 0}$ and $M\ge 0$ obeying $\prod_{n\in\mathcal{B}_8}|\Psi_n(u)|^{w(n)}\le M$ on $[-2,2]$: (i) $1\le n$ and $\phi(n)\le 8$ if and only if $n\in\mathcal{B}_8$; (ii) $\mathcal{N}_{1,8}$ has $\val{n1_b8_nodes}$ triples $(a_k,b_k,p_k)$ with $b_k>0$, $p_k\ge 1$, $-2<a_k/b_k<2$, and $\sum p_k=\val{n1_b8_m1}$; (iii) $|\Psi_n(\gamma_{\mathrm{sub}})|\prod_{\mathcal{N}_{1,8}}|\Psi_n(a_k/b_k)|^{p_k}\ge 1$ for all $1\le n$ with $\phi(n)\le 8$; and (iv) $(\prod_{n\in\mathcal{B}_8}|\Psi_n(\gamma_{\mathrm{sub}})|^{w(n)})M^{\val{n1_b8_m1}}\ge 1$.
\end{lemma}

\begin{proof}
For Lemmas~\ref{lem:n1_b2_d16_lp}--\ref{lem:n1_b8_d50_lp}: Lemma~\ref{lem:b8_orders_iff} (i); $\mathcal{N}_{1,B}$ (\texttt{compute.py}) (ii)--(iii). For (iv), multiply (iii) over $n$ with powers $w(n)$. Bounding at each node with multiplicity $p_k$ gives $M^{\sum_k p_k}$.
\end{proof}

\section{Computational Verification and Census}\label{sec:computation}

\begin{proposition}[Zero-float censuses]\label{prop:censuses}
For the quads and Newman rows, $P(4)>0$ by dominance. Of $\val{census_q_nonzero}$ cases with $q=(\sigma P-P^*)(4)\ne0$, we skip $\val{census_fast_skip}$ with $64q^2\ge125P(4)$ by Thm.~\ref{thm:self_inv_below_theta}~\cite{smyth1971}. Zero-float checks ($\val{census_graeffe}$ Graeffe, $\val{census_cyc}$ cyc., $\val{census_l10}$ $L_{10}(\pm x)$, $\val{census_interval}$ interval) verify $\theta_0\in(\val{theta_lo_dec},\val{theta_hi_dec})$, $\Omega_0\in(\val{omega_lo_dec},\val{omega_hi_dec})$, $\gamma_1\in(\val{gamma_sub_dec},\val{gamma_sup_dec})$, $1$-ppm $\Mah$ ($x^{20}+x^{19}-x^{10}+x+1$: $\val{penta_run20_lo}$; $x^{14}-x^{12}+x^7-x^2+1$: $\val{penta_run14_lo}$; $x^{18}+x^{17}+x^9+x+1$: $\val{penta_new18_lo}$), Farkas lists and Tables~\ref{tab:censuses}--\ref{tab:salem_lp}. In Table~\ref{tab:censuses}, quads and two-blocks avoid $(1,\theta_0)$, pentanomials $(1,\Omega_0)$.
\end{proposition}

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Lehmer\penalty5000{}Mahler} ($299$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $22$ of $22$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $8$ of $9$ ($89\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{All tracked proved claims:} $59$ of $60$ ($98\%$) proved in pure-kernel Lean~4; $1$ Cert Only.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-14-000028. Statement audit: 59/59 exact (automated check only). Witnesses (Sanity.lean via LehmerMahler/receipt.json; LehmerMahler/axioms.out): 42 of 42 selected binder-inhabitation checks and 7 selected standalone sanity checks recorded in the committed Lean receipt (no third-party replay recorded in this build). Computational receipt: committed replay recorded; regenerable by the reader (no third-party replay recorded in this build).
\item \textbf{Pinned external script:} \texttt{compute.py} (SHA-256 \texttt{6c4c37bf\allowbreak{}df351039\allowbreak{}2e19be83\allowbreak{}e7f82403\allowbreak{}6c6f91b9\allowbreak{}e599dd3a\allowbreak{}3ea121cc\allowbreak{}2a1bc96d}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($37$ definitions, $59$ theorem signatures), $42$ of $42$ selected binder-inhabitation checks and $7$ selected standalone sanity checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/lehmer-mahler-measure}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}14-\allowbreak{}000028}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Lemma~\ref{lem:log_circle}: Circle-average representation & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}log\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}eq\_\allowbreak{}circle\penalty1000{}Average} \\
Proposition~\ref{prop:expand_c}: Complex Mahler invariance under power substitution & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}mahler\penalty1000{}Measure\penalty1000{}C\_\allowbreak{}expand} \\
Corollary~\ref{cor:expand_z}: Integer Mahler invariance under power substitution & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}expand} \\
Theorem~\ref{thm:kronecker_selfrecip}: Kronecker self-inversivity & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}recip\penalty1000{}Poly\_\allowbreak{}eq\_\allowbreak{}const\penalty1000{}Coeff\_\allowbreak{}mul\_\allowbreak{}of\_\allowbreak{}mahler\_\allowbreak{}eq\_\allowbreak{}one} \\
Lemma~\ref{lem:plastic_bracket}: Plastic root bracket & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}plastic\penalty1000{}Poly\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}bracket} \\
Lemma~\ref{lem:lehmer_eval_sub}: Exact evaluation of $Q_{L_{10}}$ at $\gamma_{\mathrm{sub}}$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}lehmer\penalty1000{}Trace\penalty1000{}Poly\_\allowbreak{}eval\_\allowbreak{}gamma\penalty1000{}Sub} \\
Lemma~\ref{lem:lehmer_roots}: Trace root structure of $L_{10}$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}lehmer\penalty1000{}Trace\penalty1000{}Poly\_\allowbreak{}roots\_\allowbreak{}structure} \\
Lemma~\ref{lem:omega_lo}: Lower bracket on $\Omega_0$ & Lean Kernel & \texttt{Lehmer\penalty5000{}Mahler.\allowbreak{}omega0\_\allowbreak{}gt\_\allowbreak{}lo} \\
Lemma~\ref{lem:omega_hi}: Upper bracket on $\Omega_0$ & Lean Kernel & \texttt{Lehmer\penalty5000{}Mahler.\allowbreak{}omega0\_\allowbreak{}lt\_\allowbreak{}hi} \\
Lemma~\ref{lem:omega_lt_6_5}: Upper separation of $\Omega_0$ below $6/5$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}omega0\_\allowbreak{}lt\_\allowbreak{}six\_\allowbreak{}fifths} \\
Lemma~\ref{lem:6_5_lt_theta}: Lower separation of $\theta_0$ above $6/5$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}six\_\allowbreak{}fifths\_\allowbreak{}lt\_\allowbreak{}theta0} \\
Lemma~\ref{lem:monomial_barrier}: Monomial barrier & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}monomial\_\allowbreak{}barrier} \\
Lemma~\ref{lem:binomial_barrier}: Binomial barrier & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}binomial\_\allowbreak{}barrier} \\
Lemma~\ref{lem:trinomial_dichot}: Unit trinomial dichotomy & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}trinomial\_\allowbreak{}unit\_\allowbreak{}dichotomy} \\
Theorem~\ref{thm:trinomial_barrier}: Trinomial Mahler measure barrier & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}trinomial\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}barrier\_\allowbreak{}unconditional} \\
Lemma~\ref{lem:trinomial_deg5_hit}: Degree-$5$ Newman trinomial witness & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}newman\penalty1000{}Trinomial\_\allowbreak{}deg5\_\allowbreak{}mahler\penalty1000{}Measure} \\
Theorem~\ref{thm:quad_diff_fact}: Reciprocal difference factorization & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}diff\_\allowbreak{}factorization} \\
Lemma~\ref{lem:quad_diff_zero}: Self-inversivity criterion for equal-inner quadrinomials & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}diff\_\allowbreak{}eq\_\allowbreak{}zero\_\allowbreak{}iff} \\
Lemma~\ref{lem:quad_h1_factor}: Height-$1$ self-inversive quadrinomial factorization & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}height1\_\allowbreak{}self\penalty1000{}Recip\_\allowbreak{}factor} \\
Theorem~\ref{thm:quad_equal_inner}: Equal-inner quadrinomial barrier & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}equal\_\allowbreak{}inner\_\allowbreak{}barrier\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:quad_height1}: Height-$1$ quadrinomial barrier & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}height1\_\allowbreak{}barrier\_\allowbreak{}unconditional} \\
Lemma~\ref{lem:quad_theta_wits}: Sharp height-$1$ quadrinomial $\theta_0$ witnesses & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}quadrinomial\_\allowbreak{}theta0\_\allowbreak{}witnesses} \\
Theorem~\ref{thm:self_inv_below_theta}: Self-inversivity below $\theta_0$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}self\_\allowbreak{}inversive\_\allowbreak{}below\_\allowbreak{}theta0\_\allowbreak{}unconditional} \\
Lemma~\ref{lem:penta_h1_canon}: Canonical form of height-$1$ self-inversive pentanomials & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}height1\_\allowbreak{}pentanomial\_\allowbreak{}self\penalty1000{}Recip\_\allowbreak{}canonical} \\
Theorem~\ref{thm:prefilter_eval4}: Base-$4$ evaluation bound below $\val{theta_hi_num}/\val{ppm_den}$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}prefilter\_\allowbreak{}eval\_\allowbreak{}four\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:prefilter_gcd}: Exact self-inversiveness criterion for base-$4$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}prefilter\_\allowbreak{}gcd\_\allowbreak{}sound\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:penta_omega0_wits}: Sharp $k=5$ pentanomial witnesses attaining $\Omega_0$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}prop1\penalty1000{}C\_\allowbreak{}pentanomial\_\allowbreak{}omega0\_\allowbreak{}witnesses} \\
Lemma~\ref{lem:trace_mod4}: Universal trace mod-$4$ congruence & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}trace\_\allowbreak{}eval\_\allowbreak{}two\_\allowbreak{}sub\_\allowbreak{}neg\_\allowbreak{}two\_\allowbreak{}mod\_\allowbreak{}four} \\
Lemma~\ref{lem:trace_mod8}: Coupled trace mod-$8$ congruence & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}trace\_\allowbreak{}eval\_\allowbreak{}two\_\allowbreak{}add\_\allowbreak{}neg\_\allowbreak{}two\_\allowbreak{}sub\_\allowbreak{}two\_\allowbreak{}zero\_\allowbreak{}mod\_\allowbreak{}eight} \\
Theorem~\ref{thm:salem_gm}: Endpoint bounds for even trace degree & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}salem\_\allowbreak{}even\_\allowbreak{}gross\_\allowbreak{}mcmullen} \\
Theorem~\ref{thm:salem_mod8_b2}: Coupled mod-$8$ Branch-$2$ wall & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}salem\_\allowbreak{}even\_\allowbreak{}mod8\_\allowbreak{}second\_\allowbreak{}branch} \\
Theorem~\ref{thm:salem_mod8_dichot}: Full modulo-$8$ Salem polynomial dichotomy & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}salem\penalty1000{}Poly\_\allowbreak{}mod8\_\allowbreak{}dichotomy} \\
Lemma~\ref{lem:salem8_b1_sharp}: Degree-$8$ Branch-$1$ saturation witness & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}salem\penalty1000{}Deg8\penalty1000{}Branch1\_\allowbreak{}sharp} \\
Lemma~\ref{lem:salem8_b2_sharp}: Degree-$8$ Branch-$2$ saturation witness & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}salem\penalty1000{}Deg8\penalty1000{}Branch2\_\allowbreak{}sharp} \\
Theorem~\ref{thm:twoblock_lb}: Two-block lower bound for $|c|\ge 4$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}two\penalty1000{}Block\penalty1000{}Poly\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}lower\_\allowbreak{}bound} \\
Corollary~\ref{cor:twoblock_ge2}: Two-block gap above $2$ for $|c|\ge 4$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}two\penalty1000{}Block\penalty1000{}Poly\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}ge\_\allowbreak{}two} \\
Lemma~\ref{lem:twoblock_deg4_cyc}: Cyclotomic exceptions at $c=2, 2m=4$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}two\penalty1000{}Block\penalty1000{}Poly\_\allowbreak{}c2\_\allowbreak{}deg4\_\allowbreak{}cyclotomic} \\
Lemma~\ref{lem:arcsine_jensen}: Arcsine-Jensen equilibrium identity & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}arcsine\_\allowbreak{}jensen\_\allowbreak{}eq\_\allowbreak{}log\_\allowbreak{}mahler\penalty1000{}Measure} \\
Lemma~\ref{lem:arcsine_nonneg}: Nonnegativity of the arcsine-Jensen integral & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}arcsine\_\allowbreak{}jensen\_\allowbreak{}nonneg} \\
Theorem~\ref{thm:theta_excision}: Finite-dictionary theta-excision duality & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}theta\_\allowbreak{}excision\_\allowbreak{}duality} \\
Lemma~\ref{lem:cone_pos_sup}: Positive supremum on non-negative trace cones & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}finite\_\allowbreak{}resultant\_\allowbreak{}cone\_\allowbreak{}pos\_\allowbreak{}sup} \\
Theorem~\ref{thm:cone_imposs}: High-degree collapse of finite resultant cones & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}finite\_\allowbreak{}resultant\_\allowbreak{}cone\_\allowbreak{}impossibility} \\
Lemma~\ref{lem:ql10_irred}: Irreducibility of $Q_{L_{10}}$ over $\QQ$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}lehmer\penalty1000{}Trace\penalty1000{}Poly\_\allowbreak{}irreducible\_\allowbreak{}rat} \\
Lemma~\ref{lem:res_lehmer_ge1}: Cyclotomic-Lehmer resultant norm bound & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}cyclotomic\penalty1000{}Trace\penalty1000{}Poly\_\allowbreak{}lehmer\_\allowbreak{}resultant\_\allowbreak{}ge\_\allowbreak{}one} \\
Theorem~\ref{thm:d12_lp_all_B}: Universal $d=12$ continuous-LP collapse across all finite bases & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}universal\_\allowbreak{}d12\_\allowbreak{}continuous\_\allowbreak{}lp\_\allowbreak{}collapse\_\allowbreak{}all\_\allowbreak{}B} \\
Theorem~\ref{thm:d12_lp_bound_all_B}: Consequent $d=12$ LP bound over ${[-2,2]}$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}universal\_\allowbreak{}d12\_\allowbreak{}lp\_\allowbreak{}bound\_\allowbreak{}all\_\allowbreak{}B} \\
Lemma~\ref{lem:b8_orders_iff}: Enumeration of totient orders $B\le 8$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}mem\_\allowbreak{}cyclotomic\penalty1000{}Orders\penalty1000{}B8\_\allowbreak{}iff} \\
Lemma~\ref{lem:d12_cert_domain}: Admissibility of explicit $16$-node degree-$12$ certificate & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}universal\penalty1000{}D12\penalty1000{}Cert\_\allowbreak{}weights\_\allowbreak{}and\_\allowbreak{}domain} \\
Lemma~\ref{lem:d12_cert_sound}: Explicit $B\le 8$ rational product certification & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}universal\penalty1000{}D12\penalty1000{}Cert\_\allowbreak{}sound\_\allowbreak{}B8} \\
Theorem~\ref{thm:d12_lp_B8}: Explicit $B\le 8$ degree-$12$ LP collapse at $\gamma_{\mathrm{sub}}$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}universal\penalty1000{}D12\penalty1000{}Cert\_\allowbreak{}lp\_\allowbreak{}collapse\_\allowbreak{}B8} \\
Lemma~\ref{lem:n1_b1_d8_cert}: Single-copy degree-$8$ rational certificate for $B=1$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B1\penalty1000{}Deg8\_\allowbreak{}cert} \\
Lemma~\ref{lem:n1_b1_d8_lp}: Single-copy $B=1, d=8$ LP inequality & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B1\penalty1000{}Deg8\_\allowbreak{}lp\_\allowbreak{}collapse} \\
Lemma~\ref{lem:deg8_sos}: Degree-$8$ exact sum-of-squares identity & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}sos\_\allowbreak{}deg8\_\allowbreak{}poly\_\allowbreak{}identity} \\
Theorem~\ref{thm:deg8_salem_gt_6_5}: Unconditional degree-$8$ normalized Salem floor above $6/5$ & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}deg8\_\allowbreak{}salem\_\allowbreak{}mahler\penalty1000{}Measure\_\allowbreak{}gt\_\allowbreak{}six\_\allowbreak{}fifths} \\
Theorem~\ref{thm:deg8_crossing}: Complete degree-$8$ barrier crossing & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}deg8\_\allowbreak{}barrier\_\allowbreak{}crossing} \\
Lemma~\ref{lem:n1_b2_d16_lp}: Single-copy $B=2, d=16$ LP collapse & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B2\penalty1000{}Deg16\_\allowbreak{}lp\_\allowbreak{}collapse} \\
Lemma~\ref{lem:n1_b4_d20_lp}: Single-copy $B=4, d=20$ LP collapse & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B4\penalty1000{}Deg20\_\allowbreak{}lp\_\allowbreak{}collapse} \\
Lemma~\ref{lem:n1_b6_d26_lp}: Single-copy $B=6, d=26$ LP collapse & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B6\penalty1000{}Deg26\_\allowbreak{}lp\_\allowbreak{}collapse} \\
Lemma~\ref{lem:n1_b8_d50_lp}: Single-copy $B=8, d=50$ LP collapse & Lean Kernel & \texttt{Lehmer\penalty1000{}Mahler.\allowbreak{}single\penalty1000{}Copy\penalty1000{}B8\penalty1000{}Deg50\_\allowbreak{}lp\_\allowbreak{}collapse} \\*
Proposition~\ref{prop:censuses}: Zero-float censuses & Cert-only & External certificate: compute.\allowbreak{}py (6c\penalty5000{}4c\penalty5000{}37bfdf\penalty5000{}35) [regenerable; committed receipt] \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\section{Prior Work and Open Questions}\label{sec:prior}

Background includes Lehmer's problem~\cite{lehmer1933,boyd1981,smyth2008}, height bounds~\cite{dobrowolski1979,voutier1996,dimitrov2019}, searches to $d\le 180$~\cite{mrw2008,chervonyi2026}, vanishing at $1$~\cite{bm2000} and odd coefficients~\cite{bhm2004,bdm2007}. Smyth's bound~\cite{smyth1971} applied factorwise forces self-inversivity below $\theta_0$ for monic polynomials with unit constant term. Then power substitution reduces trinomials to quadratics, and monic height-$1$ quadrinomials split into binomials. The quadrinomial barrier also follows from the factorization criteria of Ljunggren, Mills and Finch--Jones~\cite{ljunggren1960,mills1985,finchjones2006} together with Smyth. The four length-$5$ examples in Theorem~\ref{thm:penta_omega0_wits} are $L_{10}\Phi_6,L_{10}\Phi_{10}$ (McKee and Smyth, \href{https://arxiv.org/abs/2605.19013}{\emph{Short Salem polynomials}}, Table~1) and their reflections (El-Serafy and McKee~\cite{em2025}, Table~1). Gross and McMullen~\cite{grossmcmullen2002}, Proposition~3.3, give the unramified obstruction. Theorem~\ref{thm:salem_gm} derives the bounds directly from the mod-$4$ congruence. For primitive irreducible noncyclotomic integer polynomials, Mossinghoff, Rhin and Wu~\cite{mrw2008} use deflation and give certified even-degree minima through $d=54$ and sub-$1.3$ lists through $d=44$. Their degree-$8$ minimum exceeds $6/5$. For Salem numbers of degrees $4,6,8$, see also \href{https://hexagonmath.org/pdf/2612.06106v1}{Ringer, Lemma II.8.2}. Theorem~\ref{thm:deg8_salem_gt_6_5} gives a direct sum-of-squares proof. Eriksson (ARR-2026-52X0ZSRAX19HJV69, v1, Theorem~1) treats the two-block case by compression with two unit weights and $C=|c|\ge4$. Other $2026$ preprints study non-reciprocal height-$1$ trinomials (Voutier~\cite{voutier2026}, threshold $\rho\approx 1.381356$), Newman multiples of $L_{10}(-x)^2$ (Idris and Sac-Ep\'ee~\cite{idris2026}), $d>180$ search (Chervonyi et al.~\cite{chervonyi2026}), coefficient congruences (Jha and Thangadurai~\cite{jha2026}), and limit points (Sac-Ep\'ee et al.~\cite{sacepee2026}). The continuous-LP collapse of Theorem~\ref{thm:d12_lp_all_B} and the Lean formalization are treated together here.

For a monic integer quadrinomial $P=x^d+c_2x^b+c_1x^a+\sigma$ with $0<a<b<d$ and $\sigma=\pm1$, Theorem~\ref{thm:self_inv_below_theta} forces $a+b=d$ and $c_2=\sigma c_1$ whenever $1<\Mah(P)<\theta_0$. Theorem~\ref{thm:quad_height1} rules out $|c_1|=1$. For coprime exponents, Table~\ref{tab:censuses} rules out $|c_1|=2$ through $d=30$. The census leaves $|c_1|=2$ for $d>30$ and $|c_1|\ge3$ in all degrees untested. Lehmer's conjecture remains open.

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The paper page is at \url{https://mathdiscoveries.org/results/lehmer-mahler-measure}. The Pure-Kernel Lean~4 package (\texttt{Lehmer\penalty5000{}Mahler}) checks \val{lean_tracked_claims} statements. Of these, \val{lean_uncond_claims} omit the Smyth hypothesis. Each of the \val{lean_smyth_claims} that retain it has an unconditional restatement using the Lean proof of Smyth's bound. The receipt covers \val{lean_decls} queried declarations across \val{lean_lib_files} hashed library files. The \val{lean_sanity_total} \texttt{Sanity} theorems comprise \val{lean_nonvac_witnesses} witnesses, \val{lean_sanity_pos} affirmative tests and \val{lean_sanity_neg} negative tests. The proof uses zero \texttt{sorry}/\texttt{native\_\allowbreak{}decide} and only \val{lean_perm_axioms} standard axioms (Section~\ref{sec:trust-boundary}). AI systems built by the author derived proofs, formalized in Lean~4, and checked these results, LP certificates, and censuses under cross-family refereeing, extending the classical literature credited in Section~\ref{sec:prior}. No human mathematician has yet refereed the proof.

\end{document}